\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=0.94in,bottom=1.00in,headheight=14pt,headsep=15pt]{geometry}
\usepackage{graphicx,xcolor,caption,fancyhdr,titlesec,needspace}
\definecolor{accent}{HTML}{006B71}
\definecolor{ink}{HTML}{203642}
\definecolor{quiet}{HTML}{52646C}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\color{accent}\thesection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.1ex plus 0.5ex minus 0.4ex}{1.0ex}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{1.65ex plus 0.4ex minus 0.3ex}{0.65em}

\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Recovering an exterior reaction law from one fixed diffusion port},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Exact fixed-port identification for a semilinear diffusion equation},pdfkeywords={nonlinear inverse problems, reaction-diffusion equation, collocated measurement, stationary linearization}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\N}{\mathcal N}
\newcommand{\E}{\mathcal E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\supp}{\operatorname{supp}}

\numberwithin{equation}{section}
\title{Recovering an exterior reaction law\\ from one fixed diffusion port}
\author{Mark Gladden - Astra 6.2\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\rule{25mm}{1.5pt}}\par\vspace{7pt}
\noindent{\sffamily\bfseries\LARGE\color{ink}Recovering an exterior reaction law\\[2pt]from one fixed diffusion port\par}
\vspace{8pt}
\noindent{\large Mark Gladden - Astra 6.2}\quad{\small\color{quiet}EQP.ai research laboratory}\par
\vspace{6pt}
\begin{abstract}

Can a heater that always deposits heat in the same pattern identify a reaction outside that pattern? On a connected closed manifold, we drive a semilinear diffusion equation with one fixed spatial profile and measure only the integral of the state against that profile. The exact response germ for temporal inputs on one finite interval determines the metric, positive linear loss, source profile and state-analytic reaction germ up to one isometry. This is a comparison within a specified class: the reaction is exactly quadratic with positive coefficient on the source window, and a differential jet of the normalized source is an injective immersion there in both systems. Exterior coefficients need not be positive. Finite forward response derivatives and spatial limits yield matched local sources and sensors. Continuation in the duration of a positive preload then identifies stationary local heat operators, to which we apply a known wave inverse theorem. Integrating in the bias recovers the state coordinate as well as the law. When the exterior contains a nonempty open set, finitely many stationary potentials alone need not determine the law; we claim neither finite-experiment recovery nor stability from noisy scalar data.
\end{abstract}
\vspace{1pt}\noindent{\color{accent}\rule{\linewidth}{.4pt}}\par

\section{The measurement and the conclusion}

Imagine applying heat with a painted patch and reading only a weighted average over the paint. Modulating the heater changes a single number at each time, not the pattern of heat deposition. In the linear problem a first variation gives the scalar kernel $\langle b,e^{-tA}b\rangle$. Even if this kernel is known exactly, it records the squared length of the projection of $b$ onto each eigenspace, not the restrictions of eigenfunctions to the patch. Moreover, two reactions that start in degree two have exactly the same first variation if their linear operators agree. How can the measurement register a change of the reaction where there is no paint?

Two observations address different parts of this question. A quadratic term on the painted region lets temporal responses measure products of spatial profiles. Local differentiation then separates such profiles under a condition on the paint pattern. To see the exterior law, keep the original heater on at a small positive level. The eventual equilibrium lights up the entire connected manifold. Its linearization sees the slope of the reaction there, but neither the equilibrium nor that slope is itself a physical observation. We show how to infer the linearization from finite observation time and how to recover the state variable in which to interpret its slope.

\paragraph{Class of systems.}
Fix $T>0$ and an integer $d\ge 2$. Let $(M,g)$ be a connected closed smooth Riemannian $d$-manifold, $A=-\Delta_g+q$, with the convention that $-\Delta_g\ge0$. Both $g$ and the smooth real $q\ge q_0>0$ are unknown. The smooth profile $b\ge0$ is positive precisely on a proper nonempty open set $U$. The evolution and readout are
\begin{equation}\label{eq:port}
 u_t=-Au-\N(x,u)+b a(t),\quad u(0)=0,\qquad
 y_a(t)=\int_M b u_a(t)\dd V_g .
\end{equation}
Input and readout units are fixed. Our data are the exact analytic input/output germ at $a=0$ of $a\mapsto y_a|_{(0,T)}$ for smooth scalar temporal inputs. In particular inputs need not be constant in time. Spatially resolved outputs, localized perturbations of $b$ and a tunable linear loss are not supplied.

There is a common state radius $\rho>0$ for each system, with
\begin{equation}\label{eq:reaction}
 \N(x,z)=\sum_{m=2}^{\infty}n_m(x) z^m,\qquad
 \sum_{m=2}^{\infty}\|n_m\|_{C^k}r^m<\infty\quad(k\ge0,\ 0<r<\rho).
\end{equation}
The $n_m$ are smooth, not necessarily analytic in $x$. For a smooth strictly positive $\alpha$ on $M$ assume
\begin{equation}\label{eq:window}
 \N(x,z)=\alpha(x)z^2\qquad (x\in U,\ |z|<\rho).
\end{equation}
The extension of $\alpha|_U$ outside $U$ is auxiliary. The coefficients $n_2$ there may change sign and the $n_m$ for $m>2$ need not vanish. If $U$ is dense, continuity of each coefficient eliminates a genuinely nonquadratic exterior.

Set $c=\alpha b$, $\phi=\log\alpha$ and
\begin{equation}\label{eq:jet}
 D=-\Delta_g+2\langle d\phi,d\,\cdot\,\rangle_g,\qquad
 J_c:U\longrightarrow\mathbb R^{2d+1},\quad
 J_c(x)=(c,Dc,\ldots,D^{2d}c)(x).
\end{equation}
Only values on $U$ enter this jet. No choice of the exterior extension affects it.

\begin{theorem}[Fixed-port determination]\label{thm:main}
Consider two systems satisfying \eqref{eq:port}--\eqref{eq:window} in the same dimension. Assume the map $J_{c_i}$ of \eqref{eq:jet} is an injective immersion on $U_i$ for \emph{each} $i=1,2$. If the scalar response germs agree for one $T>0$, there is an isometry $I:M_1\to M_2$ carrying $U_1$ onto $U_2$ such that $q_1=I^*q_2$, $b_1=I^*b_2$, and $n_{m,1}=I^*n_{m,2}$ for every $m\ge2$. The extension of the identified patch isometry is unique. In particular one isometry matches the entire coefficient sequence, not a separate isometry for each coefficient. No comparison outside the stated two-sided class is asserted.
\end{theorem}

\paragraph{Relation to earlier results.}
The closest earlier heat problem uses the same profile for actuation and observation. With a calibrated quadratic reaction and a controllable uniform loss, Gladden \cite[Theorems~1 and~8, Appendix~C]{heatport} used finite source words to obtain a differential algebra, its moments and restricted heat pairings; complete features then gave geometric uniqueness within that class. Those pairings are not the propagators at unknown biased equilibria needed here. A calibrated quadratic model on finite cyclic graphs can identify the graph and port in specified regimes even with fixed known decay \cite{graphport}. For cubic waves, Gladden \cite[Theorems~1--2]{waveport} identified the metric, linear potential and port under spectral and overlap assumptions, and distinguished pointwise ordered cubic coefficients at fixed geometry, including changes outside the port. That comparison is not recovery of a spatially varying analytic reaction germ.

Single-receiver wave geometry with spatially variable sources \cite{tzou} and heat geometry with time-multiplexed spatial profiles and spatially resolved observation \cite{helin} use different data. Hairer and Mattingly's polynomial bracket identity \cite[Eq.~(3.5)]{hm} gives the product of two constant directions for a pointwise square. This mechanism, parabolic control saturation \cite{ners} and observation algebras in nonlinear realization \cite{cortes} do not by themselves furnish a matched sensor. Once a diffusion calculus is known, its carr\'e du champ determines the metric; see Sangha \cite[Theorem~4.1 and Corollary~4.9]{sangha}. Here the spatial profiles and their pairings must first be inferred from scalar responses; they are not controllability assertions.

Point measurements also predate this problem. On a known domain, Zeghal \cite[Theorems~3.1(i) and~3.2(i)]{zeghal} distinguished analytic state-only parabolic sources in the stated class with a suitable fixed Dirichlet drive and one interior temperature or boundary flux trace. In the elliptic setting, Kian, Liu, Wang and Zheng \cite[Theorem~2.1 and Corollary~2.2]{klwz} recover a nonincreasing analytic state-only law vanishing at zero by scaling a fixed Dirichlet profile and reading flux at one point; a sequence of positive amplitudes tending to zero suffices. For heterogeneous laws, Cristofol, Garnier, Hamel and Roques \cite[Theorem~2.1]{cghr} recover spatially piecewise analytic polynomial coefficients on a known interval using distinct, nonintersecting positive initial profiles and both value and spatial derivative at one point. Salo and Tzou \cite[Theorem~1.1]{st} recover a spatial power-law coefficient on a known Euclidean domain with one fixed boundary measure but freely varying Dirichlet inputs on a boundary patch. Neither family of spatial inputs is available in \eqref{eq:port}.

The global inverse endpoint is Saksala and Shedlock's local source-to-solution theorem \cite{ss}. Johansson, Nurminen and Salo \cite{jns} recover smooth laws near solutions from elliptic Cauchy data, with the appropriate gauge. In the parabolic boundary problem of Kian and Uhlmann \cite[proof of Theorem~1.1, (2.3)--(2.6)]{ku}, the linearized potentials determine the derivatives of transient background states, which are integrated from the zero background to identify the law on the resulting graphs. We use this parameter-integration principle at stationary backgrounds. The issue here is how one fixed interior port supplies their local propagators and places the resulting potentials in the same geometry, not a new rigidity or background-integration principle.

\section{The spatial operations encoded by time segments}

\paragraph{Normalization.}
Multiplication by $\alpha$ is unitary from $L^2(dV_g)$ to $L^2(d\nu)$ for $d\nu=\alpha^{-2}dV_g$. In $v=\alpha u$ set $h_f(v)=\int_M fv\dd\nu$ and $B_f(v)=f$. Direct differentiation gives
\begin{align}
 P&=\alpha A\alpha^{-1}=D+r,\qquad r=q+\Delta_g\phi-|d\phi|_g^2,\notag\\
 G(v)&=-Pv-H(x,v),\quad H(x,z)=\alpha(x)\N(x,z/\alpha(x)),\notag\\
 v_t&=G(v)+aB_c(v),\qquad y_a=h_c(v).\label{eq:normalized}
\end{align}
We always keep $v/\alpha$ in the state interval. Thus $H(x,z)=z^2$ there on $U$. The zeroth-order part $r$ is not the physical loss. Neither $\alpha$ nor $P$ is being assumed known.

\paragraph{What a finite word measures.}
Use $L_X h=dh[X]$, $[X,Y]=dY[X]-dX[Y]$, so $[L_X,L_Y]=L_{[X,Y]}$. A segment of constant physical input $a_j$ has pullback on observables with infinitesimal generator $L_{G+a_jB_c}$. Successive segments have independent short nonnegative durations $s_j$. Their mixed right derivative, once in each $s_j$ at zero, is the chronological product of these generators applied to $h_c$ and evaluated at the incoming state. The coefficient of $\prod_{j\in S}a_j$ selects the word with $B_c$ at exactly those positions. Segment blocks before or after a positive fixed wait are obtained by leaving that wait undifferentiated. Evaluating a receiver word at the incoming state means sampling its terminal output after the preceding forward experiment, not setting an arbitrary state by hand.

There are two different differentiations here. First, fix an integer $s>d/2$. On a sufficiently small $H^s$ ball the series \eqref{eq:reaction} defines an analytic substitution operator by the Banach algebra estimate. Its normalized version is analytic as well, by conjugation. The mild equation for $v$ has forcing $ca\in L^1(0,T;H^s)$ and locally Lipschitz drift nonlinearity. Contraction on a short interval, followed by finitely many restarts, gives an analytic map from a ball in $L^1(0,T)$ into $C([0,T];H^s)$ for zero initial state. The output derivatives at zero are continuous multilinear maps; their equality on smooth input directions extends by density and polarization. Their Taylor series therefore agree for the \emph{scalar outputs} on a common $L^1$ ball, say $\|a\|_1<\eta$. This justifies measurements for small step controls without approximating jumps in a smooth time topology.

Second, differentiate the durations of those steps. If $X=G+aB_c$ and $\Phi_X^\sigma$ is its forward flow, then at a smooth incoming state $v$,
\[
  \lim_{\sigma\downarrow0}\frac{h(\Phi_X^\sigma v)-h(v)}{\sigma}
       =dh(v)[X(v)] .
\]
Indeed $(\Phi_X^\sigma v-v)/\sigma\to X(v)$ in $H^j$ if $v\in H^{j+2}$, $j>d/2$: apply the generator to the free term of the mild equation and use continuity in the averaged forcing term. For a word of length $k$ use indices starting at $s+2k$ and ending at $s$. Each drift letter loses at most two derivatives; the other operations are multiplication, spatial pairing or differentiation of a smooth observable. A retained finite wait has smooth state dependence on each fixed scale near the orbit: its derivatives solve the successive variational mild equations. Around a smooth background with $\|u\|_\infty<\rho$, termwise spatial differentiation through any fixed order introduces only polynomial factors in $m$ in \eqref{eq:reaction}; these are absorbed using a slightly larger radius below $\rho$. This gives analytic substitution locally about that background. Taking right derivatives from the last short segment to the first proves the chronological formula without interchanging an infinite series of durations or evolving heat backwards. Smooth data permit every \emph{fixed} number of derivatives; no common high-index bound over word lengths is used.

\begin{lemma}[Local constant fields and matched sensors]\label{lem:algebra}
Let $\E_c$ be the nonunital real algebra generated by $\theta(c)$ with $\theta\in C_c^\infty((0,\infty))$, finite sums and products, and the operation $f\mapsto Df$. Its elements have compact support in $U$ and are extended by zero to $M$. For each $f\in\E_c$, both the constant field $B_f$ and linear sensor $h_f$ can be inserted in any specified finite response statistic. In two systems with equal germs identical recipes have equal statistics. This includes insertions before or after a fixed positive wait.
\end{lemma}
\begin{proof}
For profiles supported where $H$ is quadratic, direct differentiation gives
\begin{align}
 [B_f,[B_g,G]]&=-2 B_{fg},\label{eq:product}\\
 L_{B_g}L_Gh_c(v)-(L_{B_g}L_Gh_c)(0)&=-2 h_{cg}(v).\label{eq:sensor}
\end{align}
Indeed the respective nonlinear terms are $-H_{zz}fg$ and $-\int cH_z(x,v)g\dd\nu$. The linear term in the second expression is the constant $-\int cPg\dd\nu$. Both identities hold at every admissible state. For initial powers of $c$ the support may meet $\partial U$, but the profiles vanish pointwise on the complement of $U$, and all nonlinear products in these identities vanish there. Iterating \eqref{eq:product} generates $B_{c^j}$ for every $j\ge1$. Equation \eqref{eq:sensor} and the measured $h_c$ give their matching sensors.

Approximate $\theta$ on a compact interval covering the ranges of $c$ by polynomials $p_n$ with $p_n(0)=0$ in every fixed finite derivative norm. For example approximate a highest derivative uniformly, integrate with fixed initial data and pass to a diagonal sequence. Subtract the value at zero if necessary. Thus $p_n(c)\to\theta(c)$ smoothly. For every polynomial first reduce its finite word combinations \emph{exactly} to the constant field and linear sensor of $p_n(c)$. These identities also hold inside an outer word since they are identities of fields or observables on the smooth state domain. Only after this reduction take the limit in the fixed outer statistic. The finite Sobolev estimates just given make it continuous in its smooth field and sensor profiles at sufficiently high, finite indices.

To introduce $D$, take an already accessible compactly supported $f$. Its support lies in $\{c\ge\ell\}$ for some $\ell>0$ fixed by its finite recipe. A sum takes the smaller bound and differentiation does not enlarge support. Choose a scalar cutoff $\chi=\theta(c)$ equal to one on a neighborhood of that support. For $Q_f=[B_f,G]=-Pf-2vf$ and $Q_\chi=[B_\chi,G]$ the terms linear in $v$ cancel:
\begin{equation}\label{eq:cutoff}
 [Q_\chi,Q_f]=2B_{fP\chi-\chi Pf}=-2B_{Df}.
\end{equation}
On the support $P\chi=r$ and $Pf=Df+rf$. Off the support $f$ and its spatial derivatives are zero. Thus neither $r$ nor any exterior coefficient is needed. Products and \eqref{eq:cutoff} give constant fields for the entire algebra. To obtain the sensor for a general $f$, choose $\psi\in C_c^\infty((0,\infty))$ equal to $1/s$ on the relevant positive range of $c$ on $\supp f$. Then $g=f\psi(c)$ is generated and $cg=f$. Use \eqref{eq:sensor} for $g$. Its constant at zero is itself a measured word.

The order of limits matters in \eqref{eq:cutoff}. A polynomial approximation $\chi_n=p_n(c)$ to the plateau need not itself be a plateau. With $f$ fixed, the bracket at that stage gives $2B_{fP\chi_n-\chi_n Pf}$, \emph{not} $-2B_{Df}$. The affine formula for $Q_{\chi_n}$ still holds: $\chi_n=0$ wherever the exterior nonlinearity differs from the quadratic one. Smooth convergence gives $fP\chi_n-\chi_n Pf\to fP\chi-\chi Pf$ in every fixed norm, paying two derivatives. The $r$ terms cancel even before the limit; the identity $fD\chi-\chi Df=-Df$ uses the limiting plateau.

Induct on the finite tree that specifies a profile. At a node, regard its operands as insertions in the fixed bracket or observable followed by the fixed outer statistic. Approximate the operands successively, applying the lower-depth assertion with other raw words held finite. Their exact reduction leaves continuous operations on smooth profiles (products, at most two derivatives per application of $D$, and fixed flow variations). Now take the spatial limits. This argument compares two systems using a common compact range for $c$ and a common cutoff; it does not require the raw approximating word lengths to stay bounded. The final $L^2$ completion below is separate and is used only on bounded linear propagators.
\end{proof}

\section{Identifying the patch and the unbiased operator}
\begin{prop}[Patch calibration]\label{prop:patch}
The germ identifies $(U,g|_U,\alpha|_U,b|_U)$ up to a common patch isometry. Under this identification the generated physical probes $\mathcal P=\{f/\alpha:f\in\E_c\}$ correspond and are dense in $L^2(U,dV_g)$.
\end{prop}
\begin{proof}
The number $(L_{B_f}h_g)(0)=\int fg\dd\nu$ is known for any two recipes by Lemma~\ref{lem:algebra}. In particular equality of recipes as functions in either system is detected by zero squared norm of the difference, since $\nu$ has smooth strictly positive density. Identically written recipes therefore induce a bijective real algebra isomorphism between the two $\E_c$, preserving $D$ and their inner products. Since the measure is finite and has full support,
\[
 \|f\|_\infty=\lim_{k\to\infty}\|f^k\|_{L^2(\nu)}^{1/k}.
\]
The upper bound follows by the total mass estimate. A neighborhood where $|f|$ is within any positive tolerance of its maximum has positive mass and gives the reverse bound after taking roots. Thus the isomorphism preserves the uniform norm.

At a prescribed finite set of interior points choose $\theta$ equal to the identity on neighborhoods of the positive values of $c$ there. Then $D^k\theta(c)=D^k c$ near those points. Injectivity of $J_c$ gives point separation and immersion gives differentials spanning at each point. The algebra vanishes nowhere. Nonunital Stone--Weierstrass identifies its uniform completion with $C_0(U)$. The induced algebra isomorphism gives a homeomorphism of patches: the nonzero real characters are evaluations, as follows also by adjoining constants on the one-point compactification. Some $d$ generated functions form a coordinate chart near any point by the inverse function theorem. Pullback of each such coordinate is smooth, and applying the same argument to the inverse proves smooth equivalence.

The dual metric in these local coordinates is determined by
\[
 \tfrac12\{fDg+gDf-D(fg)\}=\langle df,dg\rangle_g .
\]
This follows by the Laplacian product rule, with exact cancellation of the first-order part. Thus the homeomorphism is a patch isometry. A generated cutoff equal to one on $\supp f$ for $f\in\E_c$ recovers $\int_U f\dd\nu$ by the measured pairing. Finiteness extends this integral continuously to $C_0(U)$, so the comparison carries $\nu$ as well as the Riemannian volume. In particular
\begin{equation}
 \alpha|_U=\left(\frac{d\nu}{dV_g}\right)^{-1/2},\qquad b|_U=c/\alpha.
\end{equation}
Here equality of the known scalar functions $\theta(c)$ for all cutoffs implies equality of $c$ pointwise. Uniform density in $C_0(U)$ implies $L^2(U,\nu)$ density, since $\nu$ is finite and Radon. Multiplication by $1/\alpha$ is a unitary change of density. No claim of smooth density of $\E_c$ in all smooth functions is needed.
\end{proof}

\paragraph{Extent of the jet class.}
For fixed geometry, fixed $\alpha$, and fixed smooth $b_0$ positive exactly on $U$, the sufficient condition is residual with respect to $b=b_0e^\psi$, $\psi\in C^\infty(M)$. Here is the transversality argument. Put $K=2d$. Variations of $\psi$ give arbitrary variations of the finite jets of $c$ at an interior point because multiplication by $c>0$ is invertible on jets. In normal coordinates, the leading terms of $D^k$ and $dD^k$ are $(-\Delta)^k$ and $d(-\Delta)^k$. Homogeneous perturbations of degree $2k$ realize an arbitrary new value slot, and degree $2k+1$ perturbations realize independent new gradient slots. One can use $x_1^{2k}$ and $x_1^{2k}x_j$ for $1\le j\le d$; the contracted graded maps are respectively nonzero and invertible onto these slots. Higher-degree perturbations preserve the lower-order slots. The map from the $(2K+1)$-jet to the values and gradients in \eqref{eq:jet} is therefore a submersion. For distinct $x,x'$ one can use disjoint perturbations. The difference $J_c(x)-J_c(x')$ is parametrically submersive on the off-diagonal pair space, and $dJ_c(x)[v]$ is parametrically submersive on its unit tangent counterpart. On each compact subdomain, finitely many supported bump-polynomial perturbations suffice by a finite subcover, and transversality with these parameters gives density of transverse choices. Avoidance of zero on a compact set is open. The domain dimensions $2d$ and $2d-1$ are strictly below the target dimension $2d+1$, so transversality forces avoidance. Intersect along a countable compact exhaustion. This statement concerns variation of the port in a fixed model, not genericity of the exterior law or a test from finite observations.

\begin{lemma}[From restricted heat data to a global potential]\label{lem:global}
Let $L=-\Delta_g+Q$ be strictly positive with real smooth time-independent potential on a connected closed manifold of the stated dimension. For two such systems suppose a patch isometry carries all bilinear pairings of $R_Ue^{-tL}E_U$ to one another on an open interval of positive times. Here $U$ is nonempty and open, $E_U$ extends functions by zero, and $R_U=E_U^*$. Then an isometry of the full manifolds extends the patch identification and carries the potentials to one another.
\end{lemma}
\begin{proof}
The pairings are real analytic in $t>0$, hence agree for all positive times. Their Laplace transforms give the restricted resolvent $R_U(s+L)^{-1}E_U$ for $s>0$. On a compact manifold the resolvent is meromorphic with residues at $s=-\lambda$ equal after restriction to $R_U\Pi_\lambda E_U$. No eigenspace disappears: its restriction map $S$ is injective by elliptic unique continuation from an open set, and the residue $SS^*$ has rank $\dim\ker(L-\lambda)$. The scalarized resolvent identity theorem gives equality of every restricted projector on the identified $L^2$ patch, without choosing a basis.

Spectral calculus then gives equality of
\[
 R_U\frac{\sin(t\sqrt L)}{\sqrt L}E_U
 =\sum_\lambda\frac{\sin(t\sqrt\lambda)}{\sqrt\lambda}\,
             R_U\Pi_\lambda E_U.
\]
This is an operator pairing obtained from spectral calculus, not a pointwise sum of kernels. The multipliers are bounded and the paired spectral coefficients are absolutely summable by Cauchy--Schwarz. Convolve the kernel in time with a smooth source $F$ compactly supported in $(0,\infty)\times U$. The resulting restricted wave is the restriction of the zero-initial-data solution. The pairing equality transports this solution on $U_1$ to the one on $U_2$ by the very diffeomorphism $\varphi$ already identified: it gives equality in $L^2$ for every time, hence pointwise for smooth sources. Real pairings suffice also for complex sources by complexification.

This is Hypothesis~1 of Saksala and Shedlock \cite{ss}: the local wave maps intertwine under $(t,x)\mapsto(t,\varphi(x))$ for \emph{all} smooth compactly supported space--time sources. The ambient manifolds must be complete and connected; the observation sets need only be nonempty and open, with no connectedness or boundary regularity requirement in that hypothesis. The smooth lower-order coefficients are real and time independent. Take the magnetic one-forms to be zero and the scalar potentials to be $Q_i$. Their Theorem~1.1 gives an isometry whose restriction to the entire observation set is the prescribed $\varphi$ and which transports $Q_2$ to $Q_1$. The magnetic gauge has vanishing differential in this subcase and equals one on the patch, hence everywhere. This uses the full wave maps just derived, not a wave inverse theorem for one scalar signal.
\end{proof}

At zero input and zero state the linearized propagator is $e^{-tP}$. Inserting a source before and a sensor after an undifferentiated wait gives, for $f,g\in\E_c$,
\begin{equation}\label{eq:zeroheat}
 (L_{B_f}(h_g\circ\Phi_0^t))(0)
 =\langle g,e^{-tP}f\rangle_\nu
 =\langle g/\alpha,e^{-tA}(f/\alpha)\rangle_{dV_g},\quad 0<t<T.
\end{equation}
Here $\Phi_0$ denotes the zero-input normalized flow. These are bounded pairings, so the density from Proposition~\ref{prop:patch} supplies the full restricted operator. Lemma~\ref{lem:global} identifies $M,g,q$ globally. Since this isometry agrees with the patch isometry on all of $U$, it also matches the extensions of $b|_U$ by zero. A measurement of a lowest eigenvalue alone could not give the spatial potential $q$.

\section{Stationary linearizations from a finite time interval}
We return to physical state coordinates. In this section $\Phi_\epsilon^t$ denotes the physical flow for constant temporal input $a=\epsilon$ and $W_\epsilon(R)=\Phi_\epsilon^R(0)$. Multiplication by $\alpha$ conjugates this flow to the normalized flow, carrying physical source and sensor $p=f/\alpha$ to the paired symbols used above.

\begin{lemma}[Small positive equilibria]\label{lem:equil}
For all sufficiently small positive $\epsilon$ there exists a unique small stationary branch $w_\epsilon$ with $w_0=0$, analytic in $\epsilon$, satisfying
\begin{equation}\label{eq:equil}
 Aw_\epsilon+\N(x,w_\epsilon)=\epsilon b .
\end{equation}
It is strictly positive everywhere. With $\kappa=q_0/2$,
\begin{align}
 \|w_\epsilon\|_\infty&\le\epsilon\|b\|_\infty/\kappa,\qquad 0\le W_\epsilon(R)\le w_\epsilon,\notag\\
 \|w_\epsilon-W_\epsilon(R)\|_\infty
 &\le e^{-\kappa R}\|w_\epsilon\|_\infty\qquad(R\ge0).
 \label{eq:decay}
\end{align}
\end{lemma}
\begin{proof}
By compactness and $\N_z(x,0)=0$, choose $0<\delta<\rho$ with $q+\N_z(x,z)\ge\kappa$ throughout $|z|\le\delta$. The elliptic map in \eqref{eq:equil} is analytic on a small ball, for example from $H^{s+2}$ to $H^s$, $s>d/2$. Its derivative in $w$ at zero is the elliptic isomorphism $A$ on these scales. The implicit-function theorem gives a small analytic branch and elliptic bootstrapping gives smoothness. The equation can be written
\[
 \left[-\Delta_g+q+\int_0^1\N_z(x,\theta w_\epsilon)\dd\theta\right] w_\epsilon=\epsilon b .
\]
The coefficient is bounded below by $\kappa$. Positivity and the strong maximum principle on connected $M$ give strict positivity since $b\not\equiv0$, and the maximum principle gives the first bound. The same secant argument proves uniqueness among small solutions.

Shrink the bias interval so that the entire branch stays inside $|w|<\delta$. Zero is a subsolution and $w_\epsilon$ a supersolution, so comparison keeps the orbit between them. Parabolic continuation on this bounded state range is global (equivalently extend the nonlinearity smoothly with bounded derivatives outside the interval first). The difference $w_\epsilon-W_\epsilon(R)$ solves a linear parabolic equation whose total secant potential is at least $\kappa$. Comparison with $e^{-\kappa R}\|w_\epsilon\|_\infty$ proves \eqref{eq:decay}. Autonomy and comparison also give $W_\epsilon(R+h)\ge W_\epsilon(R)$ for $h\ge0$. No positivity of $\N_z$ throughout the exterior nor any large-state dissipativity has been used.
\end{proof}

\begin{prop}[Acquisition around a bias]\label{prop:bias}
In the same geometric identification as \eqref{eq:zeroheat}, the scalar germ determines the multiplication potentials
\begin{equation}\label{eq:ve}
 V_\epsilon(x)=\N_z(x,w_\epsilon(x))
\end{equation}
for every sufficiently small positive $\epsilon$.
\end{prop}
\begin{proof}
Fix $p,r\in\mathcal P$ and $0<t<T$. At first take only $0<R<T-t$. Preload with the constant scalar input for time $R$, insert a source word, wait for time $t$ at the same bias, and insert a sensor word. Lemma~\ref{lem:algebra} and conjugation give the number
\begin{equation}\label{eq:K}
 K_{\epsilon,R}^{r,p}(t)=\langle r,D\Phi_\epsilon^t(W_\epsilon(R))p\rangle_{dV_g}.
\end{equation}
The source insertion is an infinitesimal direction of the state after the preload, not a physical local actuator. Both word blocks fit in the remaining open interval; Figure~\ref{fig:preload} shows their order. The same state-independent word identities hold when their surrounding state is nonzero. In particular subtracting the zero-state constant in \eqref{eq:sensor} makes its remaining part a linear functional of the current state.

\par\medskip\noindent\begin{minipage}{\linewidth}
\captionsetup{type=figure}\centering\includegraphics[width=.97\linewidth]{figures/preload.pdf}
\caption{Acquiring a biased heat pairing. The upper row orders the segments of a finite experiment, not their durations. Each finite word statistic uses derivatives across runs with varied short segments. General local profiles require the spatial limits of Lemma~\ref{lem:algebra}; no physical actuator or sensor is added. For fixed $t$ the data give \eqref{eq:K} on $0<R<T-t$. The lower row uses uniqueness of analytic continuation before taking $R\to\infty$; it does not extend the observation interval.}
\label{fig:preload}
\end{minipage}\par\medskip

Choose the bias interval also to satisfy $\epsilon T<\eta/2$, where $\eta$ is the common finite-horizon input radius in Section~2. Extend the observed control by zero after its sampled output. For each fixed approximating word, keep the amplitudes of the short segments bounded and their total duration small enough that the entire control has $L^1$ norm below $\eta$. The two scalar outputs then agree for each such forward experiment. At this fixed bias take its finite right derivatives, subtract the sensor constant and pass to the successive spatial limits of Lemma~\ref{lem:algebra}. Thus \eqref{eq:K} agrees on $0<R<T-t$. The common ball is a ball for the physical input/output map, \emph{not} a bound on derivatives of arbitrarily long words. No trajectory of duration exceeding $T$ has been observed.

For fixed bias and $t$, the right side of \eqref{eq:K} is real analytic in $R$ on $(0,\infty)$. Indeed $-A$ is sectorial with analytic semigroup on an adequate Sobolev space. The analytic semilinear mild equation supplies an analytic semiflow for positive time and an analytic dependence on the initial state \cite{angenent}. More concretely, starting a short time earlier, solve the local variation-of-constants equation by contraction on a small complex-time sector, integrating on radial segments. Boundedness of the analytic semigroup on a smaller sector and a short time give the contraction. The local solution is holomorphic inside the sector and in the initial value near the real orbit. The smooth small-state solution can be restarted this way before any given positive $R$; local neighborhoods can be chosen along each finite orbit segment. This proves time analyticity near $R$ and analyticity of the derivative of the subsequent finite-$t$ flow in its incoming state. It does not imply analyticity at the initial zero-duration corner. Thus equality of the measured function on $0<R<T-t$ forces equality for every $R>0$.

Let $U_R(t)=D\Phi_\epsilon^t(W_\epsilon(R))$ and $L_\epsilon=A+V_\epsilon$. The variational equation and its stationary limit have generators
\[
 -A-\N_z(x,W_\epsilon(R+t))\quad\text{and}\quad -L_\epsilon.
\]
Both evolution operators have $L^2$ norm bounded by $e^{-\kappa h}$ over time $h$ by the energy inequality. With $C_2=\sup_{x,|z|\le\delta}|\N_{zz}(x,z)|$, Duhamel's formula and \eqref{eq:decay} give
\begin{align}
 \|U_R(t)-e^{-tL_\epsilon}\|_{2\to2}
 &\le C_2\|w_\epsilon\|_\infty
   e^{-\kappa(R+t)}\int_0^t e^{-\kappa s}\dd s .\label{eq:duhamel}
\end{align}
In fact the three exponential factors inside the Duhamel integral correspond to the evolution after time $s$, the coefficient difference at $R+s$, and the evolution before $s$. Sending $R\to\infty$ in the analytically determined statistic thus yields the stationary local heat pairing. Boundedness extends it from paired profiles to the whole local $L^2$ space. This uses analytic continuation for uniqueness, not as a stable extrapolation procedure.

Lemma~\ref{lem:global} applies to $L_\epsilon$ since its smooth time-independent total potential satisfies $q+V_\epsilon\ge\kappa$. For each $\epsilon$ the isometry extends the \emph{same} patch isometry from Proposition~\ref{prop:patch}. Two global isometries agreeing on a nonempty open set have the same value and differential at one point there, and then agree along geodesics on connected complete $M$. Each isometry is therefore the one already obtained for $A$. Subtract its known $q$ to identify \eqref{eq:ve} globally.
\end{proof}

\section{From slopes to the exterior law}
Differentiate the equilibrium equation \eqref{eq:equil} in the bias. The critical advantage of measuring the biased potential is that the equation for the derivative of the unknown state is now linear:
\begin{equation}\label{eq:branchder}
 Z_\epsilon:=\partial_\epsilon w_\epsilon=(A+V_\epsilon)^{-1}b .
\end{equation}
All entries on the right are identified in one geometry. The maximum principle gives $Z_\epsilon(x)>0$, including outside the source window. Integration in the parameter gives the pair of observable functions
\begin{equation}\label{eq:pair}
 w_\epsilon=\int_0^\epsilon Z_s\dd s,\qquad
 \N(\cdot,w_\epsilon)=\int_0^\epsilon V_s Z_s\dd s .
\end{equation}
Indeed the second integrand is the derivative of the left side by the chain rule, and its initial value vanishes. Equivalently the right side equals $\epsilon b-Aw_\epsilon$. In particular one must recover $w_\epsilon$ as well as $V_\epsilon$: knowing slopes indexed by experiment does not at once index them by state. Figure~\ref{fig:state} illustrates this distinction.

\begin{figure}[htbp]
\centering\includegraphics[width=.97\linewidth]{figures/state-law.pdf}
\caption{Reindexing by state at the fifth, unactuated vertex of the example in Section~\ref{sec:path}. In both panels, labels 1--4 denote the same four bias levels, $0.025$, $0.05$, $0.1$ and $0.2$. Left: stationary potentials supplied to the terminal inversion. Right: the state--law pairs obtained by order-16 quadrature of \eqref{eq:pair} using the supplied potential family. These four plotted endpoints are illustrations, not sufficient data for recovering a general law.}
\label{fig:state}
\end{figure}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:patch} and \ref{prop:bias}, together with \eqref{eq:zeroheat}, identify $M,g,q,b$ and every $V_s$ for $0\le s\le\epsilon_*$ once a common small $\epsilon_*>0$ is fixed. At any $x$, $w_0(x)=0$ and the continuous function $s\mapsto w_s(x)$ has positive derivative by \eqref{eq:branchder}. Thus \eqref{eq:pair} determines $z\mapsto\N(x,z)$ on $[0,w_{\epsilon_*}(x)]$. The compact manifold has $\min_M w_{\epsilon_*}>0$. Equality on this common positive interval implies equality of all Taylor coefficients and equality of the two analytic germs at zero, including on the negative side. Smooth dependence on $x$ and the common isometry have already been preserved throughout.
\end{proof}

\paragraph{Reading the coefficients.}
Write $w_\epsilon=\sum_{j\ge1}w_j\epsilon^j$ and $V_\epsilon=\sum_{j\ge1}v_j\epsilon^j$. Coefficient comparison in $(A+V_\epsilon)w'_\epsilon=b$ gives
\begin{align}
 w_1&=A^{-1}b>0,\qquad
 w_{n+1}=-\frac{1}{n+1}A^{-1}\!\sum_{j=1}^{n}(n-j+1)v_jw_{n-j+1}.
 \label{eq:recw}
\end{align}
In $V_\epsilon=\sum_{k\ge2}kn_k w_\epsilon^{k-1}$ the first term involving $n_m$ at order $m-1$ has nonzero multiplier $mw_1^{m-1}$. Hence
\begin{equation}\label{eq:recn}
 n_m=\frac{v_{m-1}-\displaystyle\sum_{k=2}^{m-1}k n_k
         [\epsilon^{m-1}]w_\epsilon^{k-1}}{m w_1^{m-1}},\qquad m\ge2.
\end{equation}
For example $n_2=v_1/(2w_1)$ and $n_3=(v_2-2n_2w_2)/(3w_1^2)$. This is a finite formula in the jet of an \emph{already reconstructed potential family} for each fixed coefficient. It does not bound the order of the physical port responses needed to reconstruct that family.

\begin{cor}[Global quadratic reaction]
If $\N(x,z)=\alpha(x)z^2$ everywhere with $\alpha>0$, the zero-bias operator and a single positive-bias stationary potential suffice at the last step. Specifically
\[
 w_\epsilon=\epsilon(A+V_\epsilon/2)^{-1}b,\qquad
 \alpha=\frac{V_\epsilon}{2w_\epsilon}.
\]
\end{cor}
\begin{proof}
Now $V_\epsilon=2\alpha w_\epsilon$. In \eqref{eq:equil} replace $\alpha w_\epsilon^2$ by $V_\epsilon w_\epsilon/2$. The resulting elliptic operator is positive and $w_\epsilon>0$, so both operations are defined. At zero bias the division would be meaningless.
\end{proof}

\paragraph{A conditional estimate for the final curve.}
For fixed $A,b$, compare two supplied potential families on $[0,e]$ satisfying $q+V_s^{(i)}\ge\kappa$ and $\|V_s^{(i)}\|_\infty\le B$. If $\sup_s\|V_s^{(1)}-V_s^{(2)}\|_\infty\le\eta$, then
\begin{align*}
 \sup_{s\le e}\|w^{(1)}_s-w^{(2)}_s\|_\infty
 &\le e\|b\|_\infty\eta/\kappa^2,\\
 \sup_{s\le e}\|\N_1(\cdot,w^{(1)}_s)-\N_2(\cdot,w^{(2)}_s)\|_\infty
 &\le e\|b\|_\infty\eta (1/\kappa+B/\kappa^2).
\end{align*}
Indeed the maximum principle bounds the two resolvents on $L^\infty$ by $1/\kappa$. Their resolvent identity bounds the difference of the $Z_s$ by $\|b\|_\infty\eta/\kappa^2$. Apply \eqref{eq:pair} and split the difference of $V_s Z_s$ into a potential difference and a $Z_s$ difference. This estimates the graph at matched \emph{bias}, not matched state. It gives no stability estimate from the measured scalar data. A small exterior $w_1$ severely amplifies the divisions in \eqref{eq:recn}.

\section{What the assumptions prevent}

\paragraph{A finite list of stationary potentials.}
Suppose $M\setminus\overline U$ contains an open set, and choose finitely many small positive biases $e_1,\ldots,e_J$. Take nonzero smooth $\eta$ supported in that open set. For a sufficiently small nonzero scalar $\lambda$ set
\begin{equation}\label{eq:camouflage}
 \widehat{\N}(x,z)=\N(x,z)+\lambda\eta(x)z^2
                \prod_{j=1}^J(z-w_{e_j}(x))^2 .
\end{equation}
This leaves the source window and the unbiased linearization unchanged. At each listed equilibrium both the perturbation and its first state derivative vanish. The same states therefore solve the modified equations, on the same unique small branches by the secant argument (reduce $|\lambda|$ if necessary). Every listed biased potential is identical. But at every point with $\eta\ne0$ the quadratic coefficient changes by $\lambda\eta\prod_j w_{e_j}^2\ne0$. This is a collision of the intermediate stationary data, not of the full nonlinear port maps.

\paragraph{A cubic term where the heater acts.}
In physical coordinates let $F(u)=-Au-\N(x,u)$ and suppose the reaction at some $b\ne0$ is $\alpha u^2+\beta u^3$. Then $-[B_b,[B_b,F]]/2$ there equals $\alpha b^2+3\beta b^2 u$. Its value at zero agrees with the quadratic profile, but where $\beta b^2\ne0$ insertion after a positive preload gives a different, state-dependent direction. This defeats \eqref{eq:product} for the proposed access mechanism. It does not exclude all other methods for treating a general reaction on the window.

\paragraph{Covering ambiguity.}
Take a connected $k$-sheeted Riemannian covering $\pi:M_2\to M_1$, $k>1$. Use the pullback metric and loss, and put
\[
 b_2=k^{-1/2}\pi^*b_1,\qquad
 \N_2(x,z)=k^{-1/2}\N_1(\pi x,\sqrt{k}\,z).
\]
Then $u_2=k^{-1/2}\pi^*u_1$ solves the lifted problem for the same control. The integrand $b_2u_2=k^{-1}\pi^*(b_1u_1)$ compensates exactly for the degree in the volume integral, so even full nonlinear outputs agree. This also holds for arbitrarily many bias experiments. Yet the closed manifolds have different volumes. On the source set choose $\alpha_2=\sqrt{k}\,\pi^*\alpha_1$ and obtain $c_2=\pi^*c_1$ and $D_2^j c_2=\pi^*D_1^j c_1$. The jet fails injectivity on distinct lifts. One may choose a base admitting a nontrivial finite cover and use the residual port statement to meet the condition downstairs. Thus it matters that the competitor is restricted too. A lift of a localized source need not have connected positivity set.

\paragraph{Analytic and smooth germs.}
For a globally positive quadratic reference add $\eta(x)h(z)$ with $\eta\ge0$ nonzero smooth supported in the open exterior, and $h(z)=\exp(-\sigma^2/z^2)$ for $z>0$, zero otherwise, $\sigma>0$. All derivatives at zero vanish. Inductively the variational equations at zero therefore agree at every input order, giving identical Taylor jets of the scalar maps. The actual smooth response \emph{values} differ. With a small positive constant input, positivity on the connected manifold makes the states positive at positive times. The difference of the two solutions has a nonnegative source $\eta h(u_{\rm modified})$ and a bounded secant potential for the reference quadratic reaction. Positivity improvement gives a strictly positive difference for positive times, detected by $b$. More generally for $0\le a\le a_0$ comparison bounds both states by $C=a_0\|b\|_\infty/q_0$. The secant potential for the quadratic reference is at least $q_0$. Comparison with the constant forced scalar ODE yields
\[
 0\le y_{\rm reference}(t)-y_{\rm modified}(t)
 \le \|b\|_{L^1}\|\eta\|_\infty q_0^{-1}\exp(-\sigma^2/C^2).
\]
Equal Taylor data are not equality of smooth value germs. Neither this example nor the finite-bias example contradicts Theorem~\ref{thm:main}.

\paragraph{Calibration and gauges.}
Without $\N_z(x,0)=0$, replacing $q$ by $q+\chi$ and $\N(x,z)$ by $\N(x,z)-\chi z$ is invisible whenever both changes are allowed. An unknown receiver gain $\gamma$ likewise permits $u'=su$, $b'=sb$, $\N'(x,z)=s\N(x,z/s)$ and $\gamma'=\gamma/s^2$ for $s>0$. The normalization and calibrated collocation remove these ambiguities. No result here concerns noncollocated sensors, unknown initial data, singular point sources, noisy continuation or stable finite-order recovery.

\section{A finite example separating the two inversions}\label{sec:path}
The following finite system illustrates the algebra and the reconstruction of the state coordinate. Its graph is fixed, not inferred. Let $A=L+\operatorname{diag}q$, with $L$ the positive weighted graph Laplacian on a five-vertex path, with successive conductances $(1,1.3,0.8,1.1)$, $q=(0.8,1.1,0.7,1.3,0.9)$ and $b=(1,2,0,0,0)^\top$. Products below are componentwise. Take an exterior polynomial of degree four with
\begin{align*}
 n_2&=(2,3,1.2,4,2.5),&
 n_3&=(0,0,3,0.7,5),&
 n_4&=(0,0,0.6,2,1).
\end{align*}
In unnormalized variables the product field $-\tfrac12[B_b,[B_b,F]]$ equals $(2,12,0,0,0)^\top$, independent of the state. Its sensor comes from $-\tfrac12 L_{B_b}L_F h_b$ after subtraction of the constant. On vertices $(1,2)$ the matrix with columns $(b,n_2 b^2)$ is $\bigl(\begin{smallmatrix}1&2\\2&12\end{smallmatrix}\bigr)$ and has determinant $12-4=+8$. Thus the two inferred source--sensor pairs span the window without two separate physical actuators. Figure~\ref{fig:path} contrasts these local profiles with the first stationary slope. This step uses pointwise multiplication, not a differential cutoff on a graph.

\begin{figure}[htbp]
\centering\includegraphics[width=.95\linewidth]{figures/path.pdf}
\caption{Local access and exterior illumination on the fixed path. Edge labels are conductances. Both the physical profile and its product field vanish on vertices 3--5, but $w_1=A^{-1}b$, the derivative of the stationary state at zero bias, is positive there. The last row is rounded to three decimal places; its exact values are given in the text.}
\label{fig:path}
\end{figure}

For the terminal calculation, solving the first equation in \eqref{eq:recw} gives
\[
 w_1=\frac{1}{2603113}(3139485,3047960,1551810,478400,263120)^\top .
\]
For example the slope at the last vertex is $v_1(5)=5w_1(5)$. Thus $n_2(5)=5/2$ by \eqref{eq:recn}, and at the next order $v_2(5)=5w_2(5)+15w_1(5)^2$ gives $n_3(5)=5$. This vertex was neither actuated nor sensed directly. Exact rational recursion through degree six gives the displayed coefficients, with degrees five and six zero. If instead the global-quadratic one-bias division is applied to this law at $\epsilon=0.2$, the maximum quadratic coefficient error is about $0.396$.

At bias $0.1$, we compared the $2\times2$ matrix of squarefree word coefficients with the variational pairings on $b$ and $n_2b^2$ (coordinatewise product). The five cases were preload lengths $0,0.5,5$ with wait $0.4$, and stationary preloads with waits $0.15,0.6$. In each case the largest absolute entrywise difference was divided by the largest absolute entry of the variational matrix; the maximum of these five ratios was below $7.0\times10^{-13}$. The accompanying source includes the word definitions and both matrices for each case. Separately, Gauss--Legendre quadrature of \eqref{eq:pair} at biases $0.025,0.05,0.1,0.2$, with orders $8,16,32$, gives maximum absolute coordinate errors below $2.4\times10^{-11}$ for the state and $2.6\times10^{-11}$ for the law, over all biases and orders.

As a sign check, keep $n_4$ and the two source vertices fixed but replace the exterior entries of $n_2,n_3$ by $(-0.4,0,-0.7)$ and $(0.5,-0.6,0.8)$, respectively. At bias $0.02$ the three exterior entries of $V_\epsilon$ are all negative, even though $q+\N_z$ is at least $0.329632$ on $|z|\le0.06$. This is the total-potential bound used by the argument, not positivity of the exterior reaction. The quadratures take the potential curves as input. Neither they nor the word calculation performs a noisy inverse wave reconstruction or a numerical analytic continuation in preload time. In particular a graph Laplacian does not have the support locality of a differential operator in \eqref{eq:cutoff}.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}